\documentclass[11pt,a4paper,twoside,onecolumn]{article}
\usepackage[T1]{fontenc}
\usepackage[width=145mm,height=229mm,centering,headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage[expansion=false]{microtype}
\usepackage{graphicx,booktabs,xcolor,fancyhdr,needspace}
\usepackage{tikz}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=1em]{caption}
\definecolor{ink}{HTML}{213E58}
\definecolor{copper}{HTML}{99451C}
\definecolor{CrossRef}{HTML}{174A82}
\definecolor{CitationGreen}{HTML}{006051}
\definecolor{ExternalLink}{HTML}{78283A}
\definecolor{ProofLink}{HTML}{633B85}
\usepackage[colorlinks=true,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={Samuil Petkov},pdftitle={Why Thirds Cost More Than Quarters in Search on a Circle},
pdfsubject={Combinatorial search and symbolic dynamics},
pdfkeywords={MSC 68P10, MSC 37B10, combinatorial search, separating families, Sturmian words},
linkcolor=CrossRef,citecolor=CitationGreen,urlcolor=ExternalLink,filecolor=ProofLink,pdfborder={0 0 0}}
\providecommand{\proofhref}[2]{\href{#1}{\textcolor{ProofLink}{#2}}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}

\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.4ex \@plus -.5ex \@minus -.2ex}{1.15ex \@plus .2ex}
  {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-1.95ex \@plus -.4ex \@minus -.2ex}{.7ex \@plus .2ex}
  {\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\renewcommand\maketitle{%
  \thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{19.5}{23.5}\selectfont\bfseries\@title\par}
  \vspace{13pt}
  {\large\@author\par}
  \vspace{4pt}
  {\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
  \vspace{5pt}
  {\small\@date\par}
  \endgroup\vspace{16pt}}
\makeatother
\renewenvironment{abstract}
  {\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=0pt}
   \item\relax\small\noindent\textbf{Abstract.}\enspace\ignorespaces}
  {\par\medskip\noindent\textit{2020 Mathematics Subject Classification.}\enspace
   Primary 68P10, Secondary 37B10.\par
   \smallskip\noindent\textit{Keywords.}\enspace
   Combinatorial search, separating families, circle rotations, Sturmian words.
   \end{list}\vspace{4pt}}
\newtheorem{theorem}{Theorem}
\begin{document}
\title{Why Thirds Cost More Than Quarters\\in Search on a Circle}
\author{Samuil Petkov}
\date{21 December 2026}
\maketitle
\begin{abstract}
A vertex of a regular $216$-gon is hidden. Each question asks whether it lies in an arc of a prescribed length. We ask the questions in two batches, choosing the second after seeing all the answers to the first. Arcs of $54$ vertices require exactly $20$ questions in the worst case. Arcs of $72$ vertices require $23$. More generally, suppose each arc covers a fraction $p/q$ of the $N$ vertices, written in lowest terms, with $0<p/q<1/2$. For a fixed number $r\ge2$ of batches, the leading cost is $r(N\lceil q/2\rceil/q)^{1/r}$. We also study how many bits of a binary sequence generated by a rotation determine the whole sequence. The same factor $\lceil q/2\rceil/q$ appears near a rational angle. We compute how it changes as the angle moves away from that rational value.
\end{abstract}

\section{Introduction}

A searcher must locate one of 216 vertices on a circle. Each question specifies a starting vertex and asks whether the target lies among the next $a$ vertices, counting the starting vertex itself. The searcher can ask two batches of questions. All the answers to the first batch are available before the second batch is chosen. How much does it matter whether $a$ is 54 or 72?

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrr@{}}
\toprule
Arc length & First batch & Second batch, at most & Optimal total\\
\midrule
54 vertices (a quarter) & 10 & 10 & 20\\
72 vertices (a third) & 12 & 11 & 23\\
\bottomrule
\end{tabular}
\end{center}
\noindent Every arc supplies two endpoints at a fixed distance. Starting from a given vertex and repeatedly adding 54 gives four vertices, which can be paired by two arcs. Adding 72 gives three vertices. Covering all three by endpoints still requires two arcs. The same parity constraint determines the leading cost for any fixed rational fraction of the circle.

We consider deterministic strategies. A round is a batch of simultaneous questions. The cost is the largest total number of questions asked for any target. This is the rounds model of search~\cite{aa,bpr,gv}. In a single round one needs a separating family, meaning that each pair of targets gives different answers to at least one question~\cite{katona}. If every target must also give a yes answer somewhere, one obtains the coverage condition used in identifying codes~\cite{chen}. Das and Sarkar~\cite{das} study the analogous choice of unit intervals on the line. Here we ask what changes when the intervals lie on a circle and we can ask a second batch of questions.

\clearpage
\subsection{The two search problems}
Number the vertices $0,\ldots,N-1$ cyclically. In the polygon problem a question asks for membership in $a=pN/q$ consecutive vertices, starting anywhere. The endpoints of a test are its starting vertex and the first vertex beyond the arc. We assume $0<p/q<1/2$, $\gcd(p,q)=1$, and $q\mid N$. Write $P_r$ for the least cost with at most $r$ rounds.

For the second problem, sample the line $y=x+\alpha t$ at integer times $t=i$. The irrational slope $0<\alpha<1/2$ is known and the intercept $x\in[0,1)$ is unknown. We call $x$ the phase and identify $0$ with $1$ to regard it as a point on a circle. Writing $\fl{z}$ for the greatest integer at most $z$, record the changes of integer height as the binary word
\begin{equation}
 w_i=\fl{x+(i+1)\alpha}-\fl{x+i\alpha},
 \quad 0\le i<N-1 .
 \label{def}
\end{equation}
Each step adds less than one to the height, so $w_i$ is either zero or one. A question reveals one $w_i$, with one counted as yes. We want the entire word. Call the least cost $D_r(N,\alpha)$. The word records the steps of a digital straight segment~\cite{digital}. As the phase varies, the possible words are exactly the consecutive blocks of length $N-1$ in the binary coding of this irrational rotation, known as a Sturmian sequence~\cite{mh,ab}. Maximal pattern complexity asks how many different answers one can obtain on a given number of sites~\cite{kz,le}. Here the worst case is governed by the largest set of words that give the same answers.

\subsection{Main results}
Fix $r\ge2$ and a reduced fraction $p/q$ in $(0,1/2)$. Write $\ceil{u}$ for the least integer at least $u$. Put
\[
 B=N^{1/r},\qquad m=\ceil{q/2},\qquad A=\frac{m}{q}.
\]
Thus $A=1/2$ for even $q$ and $A=1/2+1/(2q)$ for odd $q$.

\begin{theorem}[Polygon search]\label{th:poly}
As $N$ tends to infinity through multiples of $q$,
\begin{equation}
 P_r = r(AN)^{1/r}+O_{q,r}(1). \label{poly}
\end{equation}
For an integer $k\ge3$, let $H=mk$. When $N=qkH^{r-1}$ the exact cost is $rH-r+1$.
\end{theorem}

For example, $q=3$, $k=6$ and $r=2$ give $H=12$ and $N=216$. This gives the second line of the table. The first line follows from the same construction with a rounding step in Section~\ref{sec:construction}.

\begin{theorem}[Rotation words]\label{th:rot}
For a fixed irrational $\alpha\in(0,1/2)$,
\begin{equation}
 D_r(N,\alpha)=r(N/2)^{1/r}+o(B). \label{irr}
\end{equation}
For irrational $\alpha_N\in(0,1/2)$ with $B|\alpha_N-p/q|\to0$,
\begin{equation}
 D_r(N,\alpha_N)=r(AN)^{1/r}+o(B). \label{rat}
\end{equation}
\end{theorem}

For odd $q$ the two constants differ. Section~\ref{sec:transition} gives the transition between them when $B|\alpha_N-p/q|$ tends to a small positive constant.

\clearpage
\section{Lower bounds from the first batch}
\subsection{From phases to ordered cells}
\enlargethispage{1.15\baselineskip}
Write $\{z\}=z-\fl{z}$ for the fractional part of $z$. The $N$ points $t_i=\{-i\alpha\}$, $0\le i<N$, divide the phase circle into $N$ cells, each containing its left endpoint and excluding its right endpoint. For $1\le j<N$ the sum of the first $j$ bits in (\ref{def}) is $\fl{x+j\alpha}$. Its only jump in $(0,1)$ is at $t_j$. These $N-1$ jumps separate the cells, with $t_0=0$ marking the left boundary. A yes answer to test $i$ means $x\in[t_{i+1},t_i)$ in cyclic order.

The angular gaps can be very unequal. We therefore number the left endpoints from $0$ to $N-1$ in increasing order and call these numbers ranks. A test covers a cell if it answers yes throughout that cell. To count a test, evaluate it at each left endpoint. Substituting $t_j=-j\alpha-\fl{-j\alpha}$ in (\ref{def}) cancels the integer shift. Test $i$ therefore covers
\begin{align}
 d_i &= \sum_{j=0}^{N-1}
  \big(\fl{(i+1-j)\alpha}-\fl{(i-j)\alpha}\big)\notag\\
 &=\fl{(i+1)\alpha}-\fl{(i-N+1)\alpha} \label{tel}
\end{align}
cells. Thus $d_i$ is $a=\fl{N\alpha}$ or $a+1$. Every rank except zero is an available start. Every boundary, including zero, is an endpoint of some test. In the polygon version all lengths equal $a$ and all starts are available.

\subsection{The cost of searching a gap}
Consider a run of consecutive cells, with $u\ge1$ rounds and a total budget of $s$ questions left. If round $j$ uses $k_j$ questions and each question can cut the run at most once, the largest number of cells we can hope to distinguish is
\[
 F_u(s)=\max_{\substack{k_1+\cdots+k_u\le s\\ k_j\ge0}}
                 \prod_{j=1}^u(k_j+1)
 \le (1+s/u)^u ,
\]
where the $k_j$ are integers. We call $F_u(s)$ the search capacity. The inequality is the arithmetic--geometric mean inequality applied to the $u$ factors. On a run of at most $a$ cells every test is constant or has just one change. Indeed its endpoints are at least $a$ ranks apart in either direction. A batch of $k$ tests can therefore make at most $k+1$ pieces. Induction on the remaining rounds gives the capacity $F_u(s)$, even when batch sizes depend on previous answers. Conversely any internal boundary can be tested, and repeated subdivision into nearly equal runs attains this capacity.

After $b\ge1$ first questions, a gap is the run from one distinct test endpoint up to, but excluding, the next. All its cells answer alike, so the second batch is the same for every target in that gap. Let $s$ be the remaining worst-case budget and $h=F_{r-1}(s)$. If $h<a$, no gap can contain $h+1$ cells, since even that subrun would exceed capacity. This argument also applies to a gap that crosses rank zero. Thus
\begin{equation}
                       2bh\ge N .                 \label{basic}
\end{equation}
If the first tests cover every cell, distinct gaps give distinct answers. Indeed, two cells with equal answers share a yes interval of at most $a+1$ cells. Its internal boundaries span at most $a-1$ ranks. No test can change twice inside it, so there is no cut between the two cells.

\clearpage
\subsection{The cost of an odd denominator}
Cover the circle by placing a window of $h$ consecutive cells at each first-round endpoint. The windows all have the same size, so this is a covering by translates~\cite{bjr}. The endpoints of a question must be the prescribed distance apart. To measure how far a test length $d_i$ is from $pN/q$, write
\[
 E=\max_i |q d_i-pN| .
\]
In the polygon problem $E=0$. When both $h<a$ and $qh\le N$, we claim
\begin{equation}
                   b(qh+E)\ge Nm .               \label{proj}
\end{equation}
To avoid divisibility assumptions, replace every cell by $q$ sites and reduce their indices modulo $N$. Each residue has $q$ preimages. A window of $qh$ sites hits at most one of them. A question can hit at most two, so each residue needs at least $m$ questions. The two projected windows of a question start at a displacement congruent to $qd_i-pN$ modulo $N$. Together they touch at most $qh+E$ residues. Double counting proves (\ref{proj}). For thirds of the 216-gon one can work directly modulo 72. Each of the 72 residues needs two questions. Each pair of windows touches just $h$ residues, giving $bh\ge144$.

We give constructions of cost $O(B)$ below. Hence for an optimal strategy $h=O(B^{r-1})=o(N)$ and both size conditions hold eventually. We may assume the first batch is nonempty by moving the first nonempty batch forward. From (\ref{basic}) and (\ref{proj}),
\begin{equation}
 h\ge\max\left\{\frac{N}{2b},\frac{AN}{b}-\frac{E}{q}\right\}.
 \label{lb}
\end{equation}
In particular $b$ is of order $B$. For polygons, $bh\ge AN$. Choose $k_1,\ldots,k_{r-1}$ attaining $h$. The arithmetic--geometric mean inequality on the $r$ factors $b,k_1+1,\ldots,k_{r-1}+1$ gives $b+s\ge r(AN)^{1/r}-r+1$. The first term of (\ref{lb}) gives the corresponding bound with $A=1/2$ whenever $h<a$.

\section{Search on a polygon}\label{sec:construction}
\subsection{One allowed length}
Write $L=N/q$ and arrange the vertices in $q$ rows of length $L$. Row $v$ and column $j$ contain vertex $vL+j$, with both indices starting at zero. Choose $k\ge3$ columns as equally spaced as possible. Within a column an arc beginning in row $v$ ends in row $v+p$ modulo $q$. This permutation is a single cycle. In the chosen columns start the $m$ arcs in the rows
\[
             (2i+\epsilon)p\bmod q,\quad 0\le i<m,
\]
where $\epsilon$ alternates between zero and one. All $q$ rows are endpoints in each chosen column. Moreover each row has a start in at least one of every two successive chosen columns within that row. Even across a row boundary consecutive starts are separated by at most $3\ceil{L/k}$. Whenever this is at most $pL$, every vertex is covered. The largest gap is $\ceil{L/k}$.

\clearpage
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.63cm,y=0.82cm,font=\small]
\fill[ink!7] (-.25,.32) rectangle (.25,-2.33);
\foreach \row/\lab in {0/0,1/72,2/144}{
 \draw[black!33,line width=.45pt] (0,-\row)--(5.35,-\row);
 \node[anchor=east,text=ink] at (-.39,-\row){\lab};
 \foreach \j in {0,...,5}{
   \draw[ink,fill=white,line width=.8pt] (\j,-\row) circle (2.5pt);
 }}
\foreach \j in {0,...,5}{
 \fill[ink] (\j,0) circle (2.7pt);
 \pgfmathtruncatemacro{\rr}{2-mod(\j,2)}
 \fill[ink] (\j,-\rr) circle (2.7pt);
 \node[text=black!75] at (\j,.60){$+\the\numexpr12*\j\relax$};
}

\end{tikzpicture}
\caption{First batch for arcs of length 72. Add the column offset to the row label to recover a vertex. The twelve filled points are starts. Each arc ends one row below its start, cyclically. The shaded column contains the arcs from $144$ to $0$ and from $0$ to $72$. The eighteen endpoints leave gaps of twelve vertices each.}
\label{fig}
\end{figure}

Take $k$ nearest to $(AN)^{1/r}/m$. The coverage condition holds for large $N$. The first batch costs $mk=(AN)^{1/r}+O_q(1)$ and each of the $r-1$ later batches can use $\ceil{\ceil{L/k}^{1/(r-1)}}-1$ questions. This proves (\ref{poly}). When $L=kH^{r-1}$, the construction gives exactly $H$ first questions and $H-1$ per later round. To check the lower bound even for small $k\ge3$, any cheaper strategy would have
\[
 h < (rH/(r-1))^{r-1}<3H^{r-1}\le L .
\]
Thus (\ref{proj}) applies and rules it out.
\subsection{The two searches on 216 vertices}
Figure~\ref{fig} shows the construction for thirds with $q=3$ and $k=6$. The twelve questions in the first batch leave gaps of twelve vertices. Eleven further questions suffice. Conversely, a budget of 22 would force $b(s+1)\le\lfloor23^2/4\rfloor=132$, whereas the projection bound requires $b(s+1)\ge144$.

For quarters of the same polygon, $k=5$ gives ten first questions and gaps of at most eleven. A cheaper strategy would have $b(s+1)\le100$, contradicting (\ref{basic}), which requires at least 108.

\subsection{Several allowed lengths}
Let the allowed polygon widths be a fixed nonempty list of rational numbers in $(0,1/2)$. Take $Q$ to be the least common multiple of their reduced denominators and suppose $Q\mid N$. Then (\ref{poly}) holds with $q=Q$. In particular, allowing both thirds and fifths gives the factor $8/15$, smaller than either $2/3$ or $3/5$.

Indeed, projection modulo $N$ after subdividing cells into $Q$ sites works for all the lengths at once. For the upper bound write the widths as $s_j/Q$. The steps $s_j$ generate the cyclic group of order $Q$ since their common divisor with $Q$ is one. There is a path through all $Q$ rows, visiting each once, with steps among $\pm s_j$. To see this, start with a single row. When a generator enlarges the subgroup already visited, traverse a copy of the old path in each successive coset, reversing every second copy. Consecutive copies join by a step of the new generator.

Pair successive rows on this path and use its last edge if a row is left over. Each edge can be oriented in the allowed direction. Use these $\ceil{Q/2}$ tests in each of $k$ equally spaced columns, rounding as before. Add $O_Q(1)$ tests of the shortest width to cover every vertex. Two vertices with identical answers now share a shortest arc. Inside it no test changes twice, so equal answers again imply a common gap. The shortest width also suffices for all later comparisons. The same choice of $k$ proves the assertion.

\clearpage
\section{Search for a rotation word}
\subsection{Equally spaced tests}
For the first batch choose the $b$ tests whose starting ranks are $1+\fl{jN/b}$, $0\le j<b$. They cover the circle for large $N$ whenever $b$ is of order $B$. Before rounding, the two grids of starts and ends are translates by $N\alpha$. The largest gap after rounding is at most
\begin{equation}
 \frac{N}{b}\max(\{b\alpha\},1-\{b\alpha\})+4 .
 \label{grid}
\end{equation}
Indeed, (\ref{tel}) moves each ideal endpoint by at most two ranks, so a larger empty interval would contain an ideal point away from both ends.

For a fixed irrational $\alpha$, take $b=(N/2)^{1/r}+o(B)$ with $\{b\alpha\}=1/2+o(1)$. For any fixed tolerance a finite initial segment of the irrational orbit is dense to that tolerance. Every translate has the same property. Letting the tolerance decrease sufficiently slowly gives the desired integers $b$. Equation (\ref{grid}) and balanced subdivision in the later rounds prove (\ref{irr}).

If $B|\alpha_N-p/q|\to0$, take $b$ within $q$ of $(AN)^{1/r}$ so that $bp\equiv\fl{q/2}\pmod q$. The maximum in (\ref{grid}) is $A+o(1)$. In (\ref{lb}) we have $E/q\le N|\alpha_N-p/q|+1=o(B^{r-1})$. The same product bound as for polygons, now up to $o(N)$, proves (\ref{rat}).

\subsection{The transition near a rational slope}\label{sec:transition}
Let $q$ be odd and suppose $B|\alpha_N-p/q|\to c$. Put $t_0=2^{-1/r}$. Write $t$ for the first batch size measured in units of $B$. The function $g_c(t)$ below is the larger of the two lower bounds in (\ref{lb}) after dividing $h$ by $B^{r-1}$. \par
\begin{theorem}[Transition at an odd denominator]
For $0\le c\le1/(2qt_0)$,
\begin{align}
 \lim_{N\to\infty}\frac{D_r(N,\alpha_N)}{B}
 &= \min_{t>0}\left[t+(r-1)g_c(t)^{1/(r-1)}\right], \label{cross}\\
 g_c(t)&=\max\{1/(2t),A/t-c\}. \notag
\end{align}
\end{theorem}

\begin{proof}
A grid with $b$ of order $B$ gives cost $O(B)$. Thus $b/B$ stays bounded and bounded away from zero. Along a subsequence realizing the lower limit, pass to a further subsequence with $b/B\to t$. Inequality (\ref{lb}) gives $h/B^{r-1}\ge g_c(t)-o(1)$, so $s/B\ge(r-1)g_c(t)^{1/(r-1)}-o(1)$ by the capacity bound.

The expression being minimized tends to infinity at both ends of $(0,\infty)$, so it attains its minimum. For $c>0$ the two terms in $g_c$ cross at $T=1/(2qc)\ge t_0$. On $[T,\infty)$ the objective is increasing, so take a minimizer $t\le T$. For $c=0$ set $T=\infty$. Choose $b=tB+O(q)$ with $bp$ congruent modulo $q$ to $(q-1)/2$ for a slope above $p/q$, and to $(q+1)/2$ for one below. Since $tc\le1/(2q)$, the larger grid fraction in (\ref{grid}) tends to $A-tc$. The largest gap is at most $(g_c(t)+o(1))B^{r-1}$. Balanced subdivision now gives the matching upper bound.
\end{proof}

\noindent\textit{Two rounds.} For $r=2$, the expression to the left of the crossing is $t+A/t-c$. It decreases up to $\sqrt A$ and then increases. Taking the smaller of $\sqrt A$ and $T$ for $t$ gives $2\sqrt A-c$ for $0\le c\le 1/(2q\sqrt A)$, followed by $T+1/(2T)$ until $T=1/\sqrt2$. For larger $c$ the projected count and the grid need no longer agree. The argument above gives no general formula in that range.

\clearpage
\section*{Numerical checks and Lean proofs}
An exhaustive two-round search tested the finite bounds in all 110 open slope intervals cut out by fractions of denominator at most $N$ in $(0,1/2)$, summed over $3\le N\le12$. Within each such interval the ordering of the boundaries is fixed. For $N=129\,600$, just to the right of $1/3$, the bounds are 586 and 587. Just to the right of $1/4$ they are 509 and 510. We used the rational representative $p/q+1/(2qN)$, which has the same boundary order as nearby irrational slopes.

Lean checks the polygon results for one or several widths, both costs on 216 vertices, the three limits (\ref{irr}), (\ref{rat}) and (\ref{cross}), and the two explicit formulas for $r=2$. The \proofhref{https://github.com/SamPetkov/circle-search}{companion repository} contains the \proofhref{https://github.com/SamPetkov/circle-search/blob/main/CircleResults.lean}{Lean checks}, the \proofhref{https://github.com/SamPetkov/circle-search/blob/main/RotationLimits.lean}{proof of~(\ref*{cross})} and the separate programs for the numerical searches. \par\smallskip
\noindent\textit{Acknowledgments.} AI tools assisted with the mathematical arguments, the computations and the preparation of the manuscript.

\end{document}